\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=27mm,bottom=28mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Almost All Even Bernoulli Polynomials Are Irreducible},pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\eps}{\varepsilon}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\e}{\mathrm e}
\newcommand{\D}{\mathcal D}

\title{\Large\bfseries Almost All Even Bernoulli Polynomials Are Irreducible}
\author{Sultan Zhanakhmetov\\[3pt]
\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that $B_{2n}(x)$ is irreducible over the rationals for a set of positive integers $n$ of natural density one. We also obtain irreducibility of $B_{2ap}(x)$ for almost all primes $p$ for each fixed positive integer $a$. A $2$-adic interpolation and determinant argument excludes factors of small degree. To handle the remaining degrees, we relate the length of a Newton polygon edge to the number of roots of a lower-degree Bernoulli polynomial over a finite field. We bound this number on average using a large sieve estimate and the zero-free half-plane for Dedekind zeta functions of Cureton and Thorner.
\end{abstract}

\section{Introduction}
Define the Bernoulli polynomials and numbers by
\[
 \frac{te^{xt}}{\exp(t)-1}=\sum_{N\ge0}B_N(x)\frac{t^N}{N!},
 \qquad B_N=B_N(0).
\]
The conjecture that $B_{2n}(x)$ is irreducible over $\Q$ for every positive integer $n$ is discussed by Patel and Siksek \cite{PS}. Write
\[
 I(X)=\#\{1\le n\le X:B_{2n}(x)\text{ is irreducible over }\Q\}.
\]

\begin{theorem}[Density one]\label{density}
We have
\[
 \lim_{X\to\infty}\frac{I(X)}{X}=1.
\]
\end{theorem}

The proof uses the zero-free half-plane of Cureton and Thorner \cite[Theorem~1.1]{CT} as an external input. Proposition~\ref{transfer} isolates the precise hypothesis needed for this step. Theorem~\ref{density} permits exceptions of density zero and leaves the conjecture for individual degrees open.

The following result treats a family of sparse subsequences separately. We write $\pi(X)$ for the number of primes up to $X$.

\begin{theorem}\label{main}
For each fixed integer $a\ge1$,
\[
 \#\{p\le X:p\text{ prime},\ B_{2ap}(x)\text{ reducible over }\Q\}
 =o(\pi(X)).
\]
In addition, $\liminf_{X\to\infty} I(X)/X>0$ follows independently of the zero-free half-plane used in Theorem~\ref{density}.
\end{theorem}

\subsection*{Structure of the proof}
Kimura \cite{Kim} used base-$p$ digits to bound the degree of a large irreducible factor of a Bernoulli polynomial. Adelberg \cite{Ad} studied this method for higher orders. Lemma~\ref{edge} gives a direct Newton polygon proof of the two-digit case used here. We vary the prime with the index and use the large sieve to bound the number of indices for which the remaining degree is large.

Let $L(n)$ be the largest degree of an irreducible factor of $B_{2n}(x)$ over $\Q$. All logarithms are natural unless otherwise indicated.

\begin{theorem}\label{big}
For every $A>0$ there is a constant $C_A>0$ such that, for $X\ge3$,
\[
 \#\{2\le n\le X:2n-L(n)>C_A\sqrt n\,(\log n)^{A+3}\}
       \ll_A X(\log X)^{-A}.
\]
\end{theorem}

Sections~2 and~3 prove Theorem~\ref{big} by choosing a prime near $\sqrt n$ with the large sieve. Sections~4--6 interpolate a set of dyadic roots and bound the number of indices for which they support a rational factor. The resulting estimate, Theorem~\ref{count}, is uniform in the size of this set. In Section~7 we combine it with multiplicative order bounds to prove Theorem~\ref{main}, following the counting argument of Kurlberg and Pomerance \cite[Theorem 21]{KP}.

For Theorem~\ref{density} we use the same two estimates in a different way. Section~\ref{sec:small} uses Theorem~\ref{count} to exclude small factors without imposing any condition on the prime divisors of $n$. Section~\ref{sec:criterion} shows that any remaining factor degree must be close to multiples of many different integers $r$, where $r$ is the residue of $2n$ modulo $p-1$. The allowable distance depends on the number of roots of $B_r$ modulo $p$.

The decisive application of Theorem~\ref{big} is at the smaller index $r/2$. For most $r$, a single irreducible factor accounts for almost all of the degree of $B_r$. Section~\ref{sec:fields} counts its roots modulo primes via prime ideals in the field generated by one root. Here we invoke the uniform zero-free half-plane of Cureton and Thorner \cite[Theorem~1.1]{CT}. We give the dependence on the degree and discriminant explicitly because the field varies with $r$.

Throughout, $v_\ell$ denotes the valuation on $\overline{\Q}_\ell$ with $v_\ell(\ell)=1$. Roots are counted with multiplicity. We use the von Staudt--Clausen theorem in the form
\[
 v_\ell(B_j)\ge-1,\qquad
 v_\ell(B_j)=-1\ \Longleftrightarrow\ \ell-1\mid j
 \quad(j>0\text{ even}).
\]
Also $B_1=-1/2$ and $B_j=0$ for odd $j>1$.

\section{An edge of prescribed length}
\begin{lemma}\label{edge}
Let $N=2n$ and let $\ell$ be an odd prime. Suppose
\[
 N=q(\ell-1)+r,\qquad 0\le r<q<\ell.
\]
Then $B_N$ has an irreducible factor over $\Q_\ell$ of degree $N-\ell r$. In particular $L(n)\ge N-\ell r$.
\end{lemma}
\begin{proof}
Use the reciprocal polynomial
\begin{equation}\label{rec}
 F_n(y)=y^{2n}B_{2n}(1/y)
        =\sum_{j=0}^{2n}\binom{2n}{j}B_j y^j .
\end{equation}
Its constant coefficient is 1. The first coefficient of valuation $-1$ occurs at the least positive multiple $j$ of $\ell-1$ for which $\binom Nj$ is prime to $\ell$. Indeed all coefficients have valuation at least $-1$ and $B_1$ is $\ell$-integral.

The base-$\ell$ digits of $N$ are given by
\[
 N=(q-1)\ell+(\ell-q+r).
\]
By Lucas' theorem the two digits of $j$ cannot exceed the corresponding digits of $N$. Their sum must be a positive multiple of $\ell-1$. The smallest possible $j$ is obtained by taking the largest available units digit and completing the sum to $\ell-1$. This gives
\[
 j=(q-r-1)\ell+(\ell-q+r)=N-\ell r.
\]
The Newton polygon starts with the segment from $(0,0)$ to $(j,-1)$, since intermediate points have nonnegative ordinate and later points lie strictly above its supporting line. Thus exactly $j$ roots have valuation $1/j$. Each such root has local degree divisible by $j$ by ramification, and all its conjugates have the same valuation. They form a single irreducible factor. Taking reciprocals preserves degrees, and any global factor containing this local factor has degree at least $j$.
\end{proof}

\section{Finding the prime by the large sieve}
Work on $X<n\le2X$ with $X$ a sufficiently large integer. Define
\[
 \D=\{(\ell-1)/2:3\sqrt X<\ell<4\sqrt X,\ \ell\text{ prime}\}.
\]
For an integer $1\le H\le\sqrt X/10$ let
\[
 Z(n)=\sum_{d\in\D}{\bf1}_{\{n\bmod d<H\}},\qquad
 \mu=\sum_{d\in\D}\frac Hd\asymp\frac{H}{\log X}.
\]
Remainders are least nonnegative residues. The estimate for $\mu$ follows from the prime number theorem.

\begin{lemma}\label{variance}
Uniformly in this range of $H$,
\[
 \sum_{X<n\le2X}|Z(n)-\mu|^2\ll XH\log X .
\]
\end{lemma}
\begin{proof}
Write $\e(t)=\exp(2\pi it)$ and $K_H(t)=\sum_{j=0}^{H-1}\e(-jt)$. Fourier inversion gives
\[
 Z(n)-\mu=\sum_{d\in\D}\frac1d\sum_{a=1}^{d-1}
                  K_H(a/d)\e(na/d)
          =\sum_{\theta} C_\theta\e(n\theta),
\]
where equal frequencies in $(0,1)$ have been combined. Their collisions contribute to the coefficient norm. For $d,e\in\D$ the common nonzero frequencies are precisely $b/g$, $1\le b<g$, where $g=\gcd(d,e)$. Hence
\begin{equation}\label{collisions}
 \sum_\theta |C_\theta|^2
 =\sum_{d,e\in\D}\frac1{de}\sum_{b=1}^{g-1}|K_H(b/g)|^2.
\end{equation}
Write $H=ug+v$, $0\le v<g$. Full periods vanish for $b\ne0\bmod g$. Orthogonality on the remaining $v$ terms gives $gv-v^2\le gH$ for the inner sum. Moreover,
\[
 \sum_{d,e\le T}\gcd(d,e)=
 \sum_{a\le T}\varphi(a)\lfloor T/a\rfloor^2\ll T^2\log(2T).
\]
Taking $T=2\sqrt X$ and using $de\gg X$ in \eqref{collisions} yields $\sum_\theta|C_\theta|^2\ll H\log X$.

Distinct frequencies are separated modulo 1 by at least $1/(4X)$, by their denominators. The dual large sieve of Montgomery and Vaughan \cite[Theorem 1 and its dual form]{MV} now bounds the required sum by $(X+4X)\sum_\theta|C_\theta|^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{big}]
Take $H=\lceil(\log X)^{A+3}\rceil$. Lemma~\ref{variance} gives
\[
 \#\{X<n\le2X:Z(n)=0\}
 \ll\frac{XH\log X}{\mu^2}
 \ll\frac{X(\log X)^3}{H}\ll_A\frac X{(\log X)^A}.
\]
Otherwise choose $d=(\ell-1)/2$ with $n\bmod d<H$. In the division $2n=q(\ell-1)+r$ we have $r=2(n\bmod d)<2H$. Also $q\asymp\sqrt X$ and $q<\ell$ since $\ell>3\sqrt X$ and $2n\le4X$. Hence $r<q$ for large $X$. By Lemma~\ref{edge},
\[
 2n-L(n)\le\ell r<8\sqrt X H .
\]
This proves the dyadic assertion. Sum over dyadic blocks above $\sqrt X$, where the logarithms are comparable to $\log X$, and bound the smaller indices trivially. Endpoint rounding costs at most $O(\log X)$.
\end{proof}

\section{A set of dyadic roots of bounded size}\label{dy}
Fix $a\ge1$ and write $a=2^v a_0$ with $a_0$ odd. Put $D=2^{v+1}$ and $m=Da_0=2a$. For odd $t\ge1$ write $n=at$, $N=2n=mt$. Set
\[
 G_n(T)=2F_n(T-1)=2(T-1)^N B_N(1/(T-1)).
\]
The change $T=1+1/x$ preserves degrees of factors, since $B_N(0)\ne0$ and $G_n(1)=2$. The leading coefficient $2B_N$ is a dyadic unit. By \eqref{rec},
\[
 G_n(T)\equiv 1+T^N=(1+T^{a_0t})^D\pmod 2.
\]
Indeed $2B_j$ reduces to $1$ for positive even $j$, and all odd-index binomial coefficients vanish modulo $2$. Thus every root is a dyadic unit. Call a root \emph{selected} if its reduction satisfies $\overline T^{a_0}=1$. There are exactly $m$ selected roots. In fact $1+T^{a_0t}$ is separable in characteristic two, and reduction of the linear factors in a splitting field gives exactly $D$ roots above each of the $a_0$ specified residues.

If $t=p$ is an odd prime, every other root has residual order dividing $a_0p$ but not $a_0$, hence divisible by $p$. Its residue field degree is a multiple of $\ord_p(2)$. Consequently
\begin{equation}\label{small}
 \deg f<\ord_p(2),\quad f\mid G_{ap},\quad f\in\Q[T]\setminus\{0\}
 \quad\Longrightarrow\quad \text{all roots of }f\text{ are selected}.
\end{equation}

\begin{theorem}\label{count}
Let $E_a(X)$ count odd integers $1\le t\le X/a$ for which $G_{at}$ has a nonconstant rational factor all of whose roots are selected. Uniformly for $1\le a\le X$,
\[
 E_a(X)\ll a^4(\log(2X))^3
\]
with an absolute implied constant.
\end{theorem}

\subsection{Interpolation on a fixed progression}
Fix an odd $1\le b<64$ and put $t=b+64s$. Choose a finite extension $K/\Q_2$ containing $\lambda$ with $\lambda^{2D}=2$ and all $a_0$-th roots of unity. These roots of unity have distinct reductions since $a_0$ is odd. Write $\mathcal O$ for the valuation ring of $K$. Angle brackets indicate restricted power series, whose coefficients tend to zero with total degree. We use the Gauss valuation $w$ (minimum coefficient valuation) and norm $2^{-w}$, always normalized by $v_2(2)=1$.

\begin{lemma}\label{prep}
There is a monic polynomial $W(s,T)$ of degree $m$ in $T$ with coefficients in $\mathcal O\langle 2s\rangle$ whose roots at each integer $s\ge0$ are exactly the selected roots of $G_{a(b+64s)}$.
\end{lemma}
\begin{proof}
Introduce $u=2s$, write $N=Da_0(b+32u)$, and set $T=\xi(1+\lambda Z)$ for an $a_0$-th root of unity $\xi$. First consider
\[
 A=\sum_{j\ge0}\binom Nj\lambda^j Z^j .
\]
For $k\le\log_2(32D)$ at least $\lfloor j/2^k\rfloor$ of the factors $N-i$, $0\le i<j$, are divisible coefficientwise by $2^k$. Comparing with $v_2(j!)$ gives
\[
 w\left(\binom Nj\right)\ge
 -\sum_{2^k>32D}\lfloor j/2^k\rfloor\ge-j/(32D).
\]
In particular the binomials are integral for $j<32D$, and $A$ belongs to $\mathcal O\langle u,Z\rangle$. The same estimates hold with $N-1$ in place of $N$. For $1\le j<D$ the identity $\binom Nj=(N/j)\binom{N-1}{j-1}$ gives divisibility by $2$. At $j=D$ we have
\[
 \binom ND=\frac ND\prod_{i=1}^{D-1}(N/i-1)\equiv1\pmod2.
\]
For $D<j<32D$ the weight $j/(2D)$ exceeds $1/2$, and for $j\ge32D$ even $j/(2D)-j/(32D)>1/2$. The constant term of $1+A$ is $2$. Hence $\lambda^{-D}(1+A)$ reduces to $Z^D$ modulo the maximal ideal.

The Bernoulli duplication identity, obtained by splitting the generating function into its two translates, gives at integer $s\ge0$
\[
 G_{at}(T)=\sum_{j=0}^N 2^j B_j\binom Nj(T-1)^j(1+T^{N-j}).
\]
Interpolate by extending the sum to infinity and replacing $T^{N-j}$ by $AT^{-j}$. This agrees at the stated specializations since $\xi^N=1$ there. Both $T^{-1}$ and $T-1$ have norm at most one. The term $j=1$ has valuation at least one by $2\mid N$. For $2\le j<32D$ the bound is $j-1$, and thereafter it is $j-1-j/(32D)$. Thus the interpolated sum divided by $\lambda^D$ is $Z^D+E$ with $\|E\|<1$.

For clarity, divide $Z^D$ by $Z^D+E$ in the restricted series ring. At each step split the current dividend as $QZ^D+R$, $\deg_Z R<D$, record $Q,R$ and continue with $-QE$. The norms decrease geometrically. The total quotient differs from $1$ by a series of norm below one and is a unit. The total remainder $R_*$ has norm below one. Thus $P_\xi=Z^D-R_*$ is monic and is a unit times the normalized sum. At a specialization all its roots satisfy $|Z|_2\le1$ by integrality. They give $D$ roots reducing to $\bar\xi$, exhausting that residue class with multiplicities. Now take
\[
 W(s,T)=\prod_{\xi^{a_0}=1}(\xi\lambda)^D
 P_\xi\left(2s,\frac{T-\xi}{\xi\lambda}\right).
\]
The prefactors clear every power of $\xi\lambda$ in the denominators. This proves the asserted coefficient bound independently of $[K:\Q_2]$.
\end{proof}
\section{Local degrees at three and coefficient heights}
\begin{lemma}\label{three}
If $N$ is positive and even and $h=v_3(N)$, every root of $B_N(x)$ has degree at least $3^h$ over $\Q_3$.
\end{lemma}
\begin{proof}
Assume $h\ge1$. In \eqref{rec} a coefficient of valuation $-1$ occurs at $j=N$. The first such index $j$ must be even and divisible by $3^h$ by Lucas' theorem, so $j\ge2\cdot3^h$. As in Lemma~\ref{edge}, the first edge has slope $-1/j$ and there are no other negative slopes. This handles all nonintegral roots by ramification.

Write $S_k(x)=\sum_{i=0}^2(x+i)^k$. The multiplication formula at $3$ gives
\[
 3B_N(x)=\sum_{j=0}^N\binom Nj3^j B_j S_{N-j}(x)
 \equiv S_N(x)\pmod9
\]
coefficientwise. For $j=1,2$ use $3\mid\binom Nj$, and for $j\ge3$ use $v_3(3^j B_j)\ge j-1$.

Let $\alpha$ be an integral root. Lift its residue to an integer $z$ of the maximal unramified subfield of $\Q_3(\alpha)$, which has the same residue field. As $S_N$ takes the value $2$ on $\F_3$ modulo $3$, all $z+i$ are units. Put $z_i=(z+i)^{N/3}$. Then $(\sum z_i)^3\equiv S_N(z)\equiv0\pmod3$. In the unramified field $\sum z_i$ is therefore divisible by $3$. The sum of cubes identity gives
\[
 3B_N(z)\equiv \sum z_i^3\equiv3z_0z_1z_2\pmod9.
\]
Thus the constant term of $3B_N(z+Y)$ has valuation exactly one. All coefficients are integral and those of $Y^j$ for $0<j<3^h$ are divisible by $3$, since $S_N(x)\equiv S_{N/3^h}(x)^{3^h}\pmod3$. If $3^h v_3(\alpha-z)>1$, every nonconstant term at $Y=\alpha-z$ has valuation greater than one, a contradiction. Hence $0<v_3(\alpha-z)\le3^{-h}$, forcing ramification index at least $3^h$.
\end{proof}

For a polynomial $P$ write $H(P)$ for its maximum absolute coefficient and $P^*$ for a primitive integral associate when $P$ is rational and nonzero.
\begin{lemma}\label{height}
For $n\le X$ we have $\log H(G_n^*)\ll n\log(2n)$. If $f\mid G_n$ over $\Q$ and $1\le\deg f=d\le2a$, where $a\le X$, then
\[
 \log H(f^*)\ll a\log(2X).
\]
Both constants are absolute.
\end{lemma}
\begin{proof}
In \eqref{rec} the product of primes up to $2n+1$ clears denominators. The bound $|B_j|\le2j!$ (from the even zeta values, with $j=0,1$ immediate) and expansion of $(T-1)^j$ give the first estimate.

Let $g$ be the monic degree-$d$ factor of $B_N$ corresponding to $f$, $N=2n$. Its complex roots have modulus at most $4N$, since for $|x|>4N$ the nonleading terms of $B_N(x)/x^N$ sum in absolute value to at most $2\sum_{j\ge1}4^{-j}<1$. At each prime $\ell$ the roots satisfy $v_\ell(x)\ge-1/(\ell-1)$, since in \eqref{rec} all coefficients have valuation at least $-1$ and those with $j<\ell-1$ are integral. Thus every coefficient of $g$ has valuation at least $-d/(\ell-1)$ and rationality permits the common denominator
\[
 \prod_{\ell\le d+1,\ \ell\ {\rm prime}}\ell^{\lfloor d/(\ell-1)\rfloor}.
\]
Its logarithm is $O(d\log(2d))$ by partial summation of Chebyshev's bound. The coefficient sum in absolute value of $g$ is at most $(1+4N)^d$. Passing to $(T-1)^d g(1/(T-1))$ increases this bound by at most $2^d$, as required.
\end{proof}

\section{Counting the exceptional indices}
\begin{proof}[Proof of Theorem~\ref{count}]
Fix $b$ as in Lemma~\ref{prep} and one class $s\equiv c\pmod2$, $c=0,1$. For every exceptional $t=b+64s$ in this class choose a monic rational factor $f_s$ of positive degree $d_s$ supported on the selected roots. Then $d_s\le m$ and $f_s$ divides $W(s,T)$ over $K$. Its coefficients are dyadically integral by the root description. All estimates below use absolute constants. Put
\[
 L=\log_2(2X),\quad U=\lceil C aL\rceil,\quad V=aU,\qquad
 H_0=(U+1)(V+1),\quad J=\lceil H_0/2\rceil
\]
with a sufficiently large absolute $C$.

\paragraph{The matrix.}
Use the $H_0$ monomials $s^i T^j$, $0\le i\le V$, $0\le j\le U$, as columns. For each $s$ use as rows the $d_s$ coefficients of the remainders modulo $f_s$ after evaluation at $s$. Multiply these rows by $l_s^U$, where $l_s$ is the positive leading coefficient of $f_s^*$. The matrix is integral. Indeed multiplication by $T$ in the power basis modulo $f_s$ has matrix $M_s$ with $l_sM_s$ integral and entries bounded by $H(f_s^*)$. For the $j$-th power use $l_s^{U-j}(l_sM_s)^j$. Thus, writing $M$ for the maximum of one and the absolute entries, Lemma~\ref{height} gives
\[
 \log_2 M\ll (V+aU)L.
\]
For any nonzero minor $\Delta$ of size $J$, expansion of its determinant yields
\begin{equation}\label{upper}
 \log_2|\Delta|\le J\log_2(JM)\ll J(V+aU)L.
\end{equation}

\paragraph{The dyadic estimate.}
First reduce each monomial modulo $W(s,T)$ symbolically. Monic division gives a remainder of the form
\[
 \sum_{k=0}^{m-1}\sum_{e\ge0} b_{e,k}(s-c)^e T^k,\qquad b_{e,k}\in\mathcal O.
\]
Indeed the coefficients before translation belong to $\mathcal O\langle s\rangle$. At the row indices this gives the same remainder after further reduction modulo $f_s$. The column contributed by $(s-c)^eT^k$ has entries of valuation at least $e$ because $s-c$ is even and the second division is integral. In a multilinear expansion of $\Delta$, repeated pairs $(e,k)$ give zero. Applying this first to finite truncations and then passing to the limit shows that
\[
 v_2(\Delta)\ge\sum_{i=0}^{J-1}\lfloor i/m\rfloor
 \ge J^2/(4m)\qquad(J\ge4m).
\]
Since $J/(4m)\ge UV/(16a)\ge CVL/16$ and $V=aU$, this contradicts \eqref{upper} for $C$ large enough. Fix such a $C$ once and for all. The rank is less than $J$.

\paragraph{An auxiliary polynomial.}
Choose a basis of $r<J$ rows for the row space. The vectors with integral coordinates between $0$ and $B=4H_0M+1$ have at most $(2H_0MB+1)^r<(B+1)^{H_0}$ images under these rows, since $2r<H_0$. Subtracting two vectors gives a nonzero $P(s,T)\in\Z[s,T]$ of degrees at most $(V,U)$ satisfying
\[
 \log_2 H(P)\ll a^2L^2,\qquad f_s(T)\mid P(s,T)
\]
at every exceptional index in the class.

\paragraph{A specialization with no common root.}
Take the least power $3^h>U$ and choose $1\le w<64$ such that $t_0=3^h w\equiv b\pmod{64}$. Then
\[
 s_0=(t_0-b)/64\ge0,\qquad t_0\ll U,\qquad n_0=at_0\ll a^2L.
\]
This specialization need not belong to the parity class or the original interval. Divide out the largest power of $s-s_0$ common to the coefficients of $P$ in $T$. The result, still denoted by $P$, is integral, $P(s_0,T)\ne0$, and at most one exceptional index has been lost. The logarithmic height increases by $O(V\log(2+t_0))$, as follows by expanding $(s-s_0)^{-k}=s^{-k}(1-s_0/s)^{-k}$ at infinity for the removed power $k\le V$. Thus the same height estimate holds. Lemma~\ref{three} implies that each root of $G_{n_0}$ has degree over $\Q_3$ greater than $U$, so $G_{n_0}$ and $P(s_0,T)$ have no common root.

\paragraph{Bounding the zeros.}
Set $R(s)=\operatorname{Res}_T(W(s,T),P(s,T))$. As $W$ is monic, this is the determinant of multiplication by $P$ modulo $W$, including after any degree drop of $P$. On the disc $|s|_2\le2$ the Gauss norm of each coefficient of $W$ is at most one by Lemma~\ref{prep}. Monic reduction therefore gives, for $R(s)=\sum r_i s^i$,
\[
 \max_i 2^i |r_i|_2\le 2^{mV}.
\]
At $s_0$, monic division by $W(s_0,T)$ gives a quotient in $\mathcal O[T]$ for $G_{n_0}^*$, since divisibility holds over $K$. By multiplicativity $R(s_0)$ divides the nonzero integer
\[
 D_0=\operatorname{Res}_T(G_{n_0}^*,P(s_0,T))
\]
in $\mathcal O$. As $\log_2 H(P(s_0,T))\ll a^2L^2$, Hadamard's inequality on the Sylvester matrix and Lemma~\ref{height} give
\[
 v_2(R(s_0))\le\log_2|D_0|
 \ll n_0 a^2 L^2+U n_0\log(2n_0)\ll a^4 L^3.
\]
The last index attaining the maximum of $|r_i|_2$ is at most $mV+v_2(R(s_0))$, because the maximum is at least $|R(s_0)|_2$. By Strassmann's theorem this bounds the number of distinct zeros on the unit disc. Every retained index supplies such a zero by the common factor $f_s$. Adding the possible discarded index and summing over the $32$ choices of $b$ and two parities proves the theorem.
\end{proof}
\section{From large factors to irreducibility}
\begin{proof}[Proof of Theorem~\ref{main}]
Suppose $n=ap$ with $p$ an odd prime. If
\begin{equation}\label{threshold}
 2n-L(n)<\ord_p(2),
\end{equation}
divide $G_n$ by an irreducible factor of degree $L(n)$. If the quotient is nonconstant, \eqref{small} shows that $t=p$ is counted by $E_a(X)$ whenever $n\le X$.

\paragraph{Fixed multipliers.}
By the unconditional theorem of Erd\H os and Murty \cite{EM}, in the formulation of \cite[Section~2 and Lemma~1]{El}, for any positive $\delta(y)$ tending to zero, all but $o(\pi(Y))$ primes $p\le Y$ satisfy $\ord_p(2)\ge p^{1/2+\delta(p)}$. Take $\delta(y)=7\log\log y/\log y$ for large $y$. For fixed $a$, Theorem~\ref{big} with $A=2$ gives
\[
 2ap-L(ap)\le C_2\sqrt{ap}\,(\log(ap))^5
 <\sqrt p\,(\log p)^7
\]
for sufficiently large $p$ outside $O_a(Y/(\log Y)^2)$ exceptions up to $Y$. Thus \eqref{threshold} holds for almost all primes. Theorem~\ref{count} gives $E_a(aY)\ll_a(\log(2Y))^3=o(\pi(Y))$, proving the assertion for fixed multipliers.

\paragraph{Growing multipliers.}
By Kurlberg and Pomerance \cite[Lemma 20]{KP} applied to base $2$, the primes in
\[
 \mathcal P=\{p>2:\ord_p(2)>p^{0.677}\}
\]
have positive lower relative density among the primes. Precisely, with $A(y)=\#\{p\le y:p\in\mathcal P\}$, we use only
\[
 \liminf_{y\to\infty}\frac{A(y)}{\pi(y)}>0,
 \qquad\text{hence}\qquad A(y)\gg y/\log y
\]
for all sufficiently large $y$. Put $Y=X^{9/10}$. Partial summation gives
\[
 \sum_{\substack{Y<p\le X\\p\in\mathcal P}}\frac1p
 =\frac{A(X)}X-\frac{A(Y)}Y+\int_Y^X\frac{A(u)}{u^2}\,du\gg1,
\]
since $A(Y)/Y=O(1/\log Y)$ and the integral is bounded below by a positive constant times $\log(10/9)$. The integers $ap\le X$ with $p$ in this sum are distinct across pairs $(a,p)$, as $p>\sqrt X$. Their number is at least a constant times $X$ by $\lfloor X/p\rfloor\ge X/(2p)$.

Outside $O(X/(\log X)^2)$ exceptions, Theorem~\ref{big} yields
\[
 2n-L(n)\le C_2\sqrt X\,(\log X)^5<X^{0.6093}<\ord_p(2)
\]
for sufficiently large $X$. Since $a\le X^{1/10}$, the remaining reducible cases number at most
\[
 \sum_{a\le X^{1/10}} E_a(X)\ll X^{1/2}(\log(2X))^3=o(X).
\]
This proves $I(X)\gg X$.
\end{proof}

The last count restricts the size of a prime divisor of $n$. For the density-one assertion we return to Theorem~\ref{count} and instead use all primes at which $2$ has small multiplicative order.

\section{Excluding factors of small degree}\label{sec:small}

\begin{prop}\label{smallcount}
Uniformly for $2\le D\le X$, the number of integers $n\le X$ for which $B_{2n}$ has a rational factor of degree in $[1,D]$ is
\[
 \ll X\frac{\log(2D)}{\log(2X)}+X^{1/2}\log^3(2X).
\]
In particular this number is $o(X)$ whenever $\log D=o(\log X)$.
\end{prop}
\begin{proof}
Let $\mathcal S_D$ consist of $2$ and the odd primes $\ell$ with $\ord_\ell(2)\le D$. Let $a(n)$ be the largest divisor of $n$ supported on $\mathcal S_D$. Then
\[
 \frac1X\sum_{n\le X}\log a(n)
 \le \sum_{\ell\in\mathcal S_D}\frac{\log\ell}{\ell-1}
 \ll\log(2D).
\]
For $\ell\le D^2$ the last estimate follows by partial summation from Chebyshev's bound. For larger primes use
\[
 \sum_{\substack{\ell\in\mathcal S_D\\\ell>D^2}}\log\ell
 \le\sum_{j\le D}\log(2^j-1)\ll D^2.
\]
Thus at most $O(X\log(2D)/\log(2X))$ indices have $a(n)>X^{1/10}$.

Suppose $a=a(n)\le X^{1/10}$ and put $t=n/a$, which is odd. A factor of degree at most $D$ corresponds to one of the same degree in $G_n$. For each of its dyadic roots $T$, the order $u$ of $\bar T$ divides the odd part of $n$ by Section~\ref{dy}. Also $\bar T$ belongs to a residue field of degree $f\le D$ over $\F_2$, so $u\mid 2^f-1$. Every prime divisor of $u$ belongs to $\mathcal S_D$, whence $u$ divides the odd part of $a$. All these roots are selected for the same $a$. By Theorem~\ref{count} the number of such indices is at most
\[
 \sum_{a\le X^{1/10}}E_a(X)\ll X^{1/2}\log^3(2X).
\]
\end{proof}

\section{A criterion in terms of roots over finite fields}\label{sec:criterion}

For even $4\le r<p-1$, let $b_p(r)$ be the sum of the multiplicities of the roots of $B_r$ in $\F_p$. All coefficients are $p$-integral. We first relate this number to the possible degrees of global factors.

\begin{lemma}\label{distance}
Suppose $N=q(p-1)+r$ is even, with $p$ prime and $4\le r<q<p$. If $b_p(r)<r-1$, every rational factor of $B_N$ of degree $d<N-pr$ satisfies
\[
 \min_{k\in\Z}|d-kr|\le b_p(r).
\]
\end{lemma}
\begin{proof}
Write $Y=x^p-x$. By the Bernoulli multiplication formula,
\begin{equation}\label{residual}
 pB_N(x)\equiv\sum_{i=0}^{p-1}(x+i)^N
 \equiv-\binom{q-1}{r}Y^r\pmod p.
\end{equation}
Indeed, with $z=x+i$, expand $z^{p-q+r}(z+Y)^{q-1}$ over $\F_p$. The exponents of $z$ are positive and below $2(p-1)$, and only $p-1$ contributes to the sum. The displayed binomial is a unit.

We record the coefficient congruence needed for repeated roots. For $0\le j\le r-2$ and an integer $a$,
\begin{equation}\label{kummer}
 \frac{B_{N-j}(a)}{N-j}\equiv\frac{B_{r-j}(a)}{r-j}\pmod p.
\end{equation}
The denominators $N-j$ and $r-j$ are units since $N\bmod p=p-q+r>r$. To see the congruence at zero, put $s=N-j$ or $r-j$. In both cases $s\ge2$ and $s\bmod(p-1)=r-j\in[2,p-2]$. The multiplication formula gives
\[
 pB_s=\sum_{k=0}^s\binom sk p^k B_k\sum_{i=0}^{p-1}i^{s-k}
 \equiv\sum_{i=1}^{p-1}i^s\pmod{p^2},
\]
with $0^0=1$. The $k=1$ sum vanishes modulo $p$, and $p\ge7$ makes the $k=2$ term divisible by $p^2$. For $k\ge3$ use $v_p(B_k)\ge-1$. Lift $i=1,\ldots,p-1$ to the $(p-1)$st roots of unity $\omega_i$ in $\Z_p$. Since $\sum_i\omega_i^s=0$,
\[
 \frac1s\sum_{i=1}^{p-1}i^s\equiv
 \sum_{i=1}^{p-1}\omega_i^{s-1}(i-\omega_i)\pmod{p^2}.
\]
The right side is the same for both exponents. Division by $p$ proves \eqref{kummer} at zero. The difference identity $B_s(x+1)-B_s(x)=s x^{s-1}$ extends it to integer translates.

Fix $a\in\{0,\ldots,p-1\}$ and let $m$ be the multiplicity of $a$ in $B_r\bmod p$, taking $m=0$ for a nonroot. Thus $m\le r-2$. The coefficient of $Z^j$ in $pB_N(a+Z)$ is $c_j=p\binom Nj B_{N-j}(a)$. Both $\binom Nj$ and $\binom rj$ are units for $0\le j\le m$. Comparing with the Taylor coefficients of $B_r$ via \eqref{kummer} gives
\[
 v_p(c_j)\ge2\ (j<m),\qquad v_p(c_m)=1.
\]
By \eqref{residual}, $v_p(c_j)\ge1$ for $m<j<r$ and $v_p(c_r)=0$.

There are exactly $r$ integral roots in this residue class, counted with multiplicity. This follows from the first unit coefficient at index $r$ in the translated polynomial. If $m<r/2$, the line through $(m,1)$ and $(r,0)$ has ordinate strictly below $2$ for $0\le j<m$. It therefore gives a Newton edge of length $r-m$ and height one, forcing an irreducible block of that length. The contribution of this class to the degree of a rational factor is then either at most $m$ or at least $r-m$. If $m\ge r/2$, every integer in $[0,r]$ is already within $m$ of $0$ or $r$, so no edge assertion is needed.

By Lemma~\ref{edge} the $N-pr$ nonintegral roots form one local factor, unavailable when $d<N-pr$. Summing the distances to $0$ or $r$ over all integral residue classes proves the lemma.
\end{proof}

\begin{prop}\label{criterion}
Suppose that for arbitrarily small fixed $\eps\in(0,1/4)$, with $R=P^\eps$, we have
\begin{equation}\label{condition}
 \#\{(p,r):3P<p<4P,\ R\le r<2R,\ b_p(r)>R^{3/4}\}
 =o_\eps(PR/\log P)
\end{equation}
as $P\to\infty$, where $p$ is prime and $r$ is even. Then $I(X)/X\to1$.
\end{prop}
\begin{proof}
Fix such an $\eps$. Work on $X<n\le2X$, put $P=\sqrt X$ and $N=2n$. For $3P<p<4P$ let $r_p$ be the least nonnegative residue of $N$ modulo $p-1$. Write $Z_R(n)$ for the number of these primes with $R\le r_p<2R$. Since $r_p=2(n\bmod ((p-1)/2))$, this count is a difference of the two counts in Lemma~\ref{variance} with cutoffs $\lceil R\rceil$ and $\lceil R/2\rceil$. Its centering constant is $\asymp R/\log P$, and its sum of squared deviations is $O(XR\log P)$. Hence outside $O(X\log^3 P/R)=o_\eps(X)$ indices,
\[
 Z_R(n)\gg R/\log P.
\]
Each pair in \eqref{condition} occurs for $O(P)$ indices, by the congruence modulo $(p-1)/2$. The total number of incidences with these bad pairs is $o_\eps(XR/\log P)$. Thus outside another $o_\eps(X)$ indices there remain $\gg R/\log P$ primes with $b_p(r_p)\le R^{3/4}$.

Suppose such an $n$ gives a reducible polynomial. Choose a rational factor of degree $1\le d\le N/2$. For every remaining prime, $q=\lfloor N/(p-1)\rfloor\asymp P$ satisfies $r_p<q<p$, and $pr_p=O(PR)=o(X)$. Hence $d<N-pr_p$. For large $P$ the multiplicity bound is less than $r_p-1$. Lemma~\ref{distance} gives
\[
 r_p\mid d-t,\qquad t\in\Z,\quad |t|\le R^{3/4}.
\]
If $d>R^{3/4}$, all the integers $d-t$ are positive. The elementary divisor bound $\tau(u)\ll_\eta u^\eta$ for every $\eta>0$ shows that there are at most $R^{3/4}P^{o(1)}$ possibilities for $r_p$, uniformly in $d$, since $d-t\le 3P^2$. For each such $r_p$ the integer $p-1$ divides $N-r_p$, so at most $P^{o(1)}$ primes give this residue. This yields at most $R^{3/4}P^{o(1)}=o_\eps(R/\log P)$ primes, a contradiction.

Consequently $d\le R^{3/4}$. Proposition~\ref{smallcount} bounds the number of remaining indices by $O(\eps X)+o(X)$ with an absolute constant in the first term. Taking the upper limit in $X$ first and then letting $\eps$ decrease to zero gives $o(X)$ reducible cases on the dyadic interval. Summing dyadically proves the assertion.
\end{proof}

\section{Prime ideals and the density-one theorem}\label{sec:fields}

For each positive even $r$, choose a primitive integral irreducible factor $A_r$ of $B_r$ of largest degree $m_r=L(r/2)$, with positive leading coefficient $a_r$. Fix a root $\alpha_r$ and put $K_r=\Q(\alpha_r)$ and $Q_r=B_r/A_r$.

\begin{prop}[Transfer from a zero-free half-plane]\label{transfer}
Suppose there is a fixed $\delta>0$ such that, for every positive even $r$, every nontrivial zero $\rho$ of $\zeta_{K_r}$ satisfies
\[
 \operatorname{Re}\rho\le 1-\delta .
\]
Then $I(X)/X\to 1$ as $X\to\infty$.
\end{prop}

The fields above need only be chosen once, including when several factors have maximal degree. We first prove two estimates under the indicated zero bound, keeping $0<\delta\le 1/2$ fixed. Decreasing $\delta$ to this range entails no loss.

\subsection{A uniform prime ideal bound}
For a number field $K$, write $n_K=[K:\Q]$, let $\Delta_K$ be its discriminant and let $\mathrm N$ denote the absolute ideal norm. We need an upper bound for prime ideals on a fixed multiplicative interval.

\begin{lemma}\label{primeideal}
Suppose every nontrivial zero of $\zeta_K$ has real part at most $1-\delta$. Uniformly in such $K$ and $P\ge2$,
\[
 \sum_{3P<\mathrm N\mathcal P<4P}\log\mathrm N\mathcal P
 \ll P+P^{1-\delta}\big(\log|\Delta_K|+n_K\big),
\]
where $\mathcal P$ ranges over nonzero prime ideals of $K$.
\end{lemma}
\begin{proof}
Fix a nonnegative smooth function $w$ supported in $[2,5]$ with $w\ge1$ on $[3,4]$. Put $\widehat w(s)=\int_0^\infty w(u)u^{s-1}\,du$. Applying the explicit formula of Breuillard and Varj\'u \cite[Theorem~10]{BV} to $g(t)=w(e^t/P)$ gives
\begin{equation}\label{smooth}
 \sum_{\mathcal P}\sum_{k\ge1}
 (\log\mathrm N\mathcal P)\,w\left(\frac{(\mathrm N\mathcal P)^k}{P}\right)
 =P\widehat w(1)-\sum_{\rho} P^\rho\widehat w(\rho).
\end{equation}
In their Fourier transform convention, $\widehat g(-is)=P^s\widehat w(s)$. The sum on the right includes all zeros of $\zeta_K$, with multiplicities. The left side dominates the required sum. For $j\ge0$ the possible trivial zero at $-j$ has multiplicity at most $n_K$ and $|\widehat w(-j)|\ll 2^{-j}$. These terms contribute $O(n_K)$.

We include the uniform zero sum estimate. Write $r_1,r_2$ for the counts of real embeddings and conjugate pairs of complex embeddings. With the usual gamma factors
\[
 \Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2),\qquad
 \Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s),
\]
the entire function of order one
\[
 \xi_K(s)=s(s-1)|\Delta_K|^{s/2}
 \Gamma_{\mathbb R}(s)^{r_1}\Gamma_{\mathbb C}(s)^{r_2}\zeta_K(s)
\]
satisfies $\xi_K(s)=\xi_K(1-s)$. Subtracting the logarithmic derivatives of its Hadamard product at $2$ and $-1$ cancels the constant term. Thus
\[
 2\frac{\xi_K'}{\xi_K}(2)
   =\sum_{\rho}^{*}\left(\frac1{2-\rho}+\frac1{1+\rho}\right),
\]
where the star restricts the sum to nontrivial zeros. For $\rho=\beta+i\gamma$ the real part of each summand is at least $1/(2(1+\gamma^2))$ since $0\le\beta\le1$. The gamma factors at $2$ contribute $O(n_K)$ to the logarithmic derivative, and the Euler product gives
$|\zeta_K'/\zeta_K(2)|\le n_K|\zeta'/\zeta(2)|$. Consequently
\begin{equation}\label{zerosum}
 \sum_\rho^{*}\frac1{1+\gamma^2}\ll\log|\Delta_K|+n_K .
\end{equation}

By hypothesis $P^\beta\le P^{1-\delta}$. Two integrations by parts in the variable $\log u$ give $|\widehat w(\beta+i\gamma)|\ll_w(1+\gamma^2)^{-1}$ throughout the strip. Combining \eqref{smooth} and \eqref{zerosum} proves the lemma, with the same fixed weight for every $K$.
\end{proof}

\subsection{Counting roots of the large factor}
\begin{lemma}\label{fieldbound}
Assume the hypothesis of Proposition~\ref{transfer}. Let $0<\eps<\min\{\delta/3,1/4\}$ be fixed and $R=P^\eps$. Uniformly for even $R\le r<2R$,
\[
 \sum_{3P<p<4P} b_p(r)
 \ll (1+r-m_r)\frac{P}{\log P}.
\]
\end{lemma}
\begin{proof}
We give height bounds explicitly to control uniformity in the field. The proof of Lemma~\ref{height} gives $|\alpha|\le4r$ for every conjugate of $\alpha_r$. The product of primes up to $r+1$ clears the denominators of $B_r$. Gauss's lemma therefore gives $\log a_r\ll r$. Set $\beta_r=a_r\alpha_r$. Its monic minimal polynomial
\[
 U_r(T)=a_r^{m_r-1}A_r(T/a_r)
\]
has integral coefficients. Write $D_r=|\operatorname{disc}(U_r)|$. Since its roots have absolute value at most $4ra_r$,
\[
 \log|\Delta_{K_r}|\le\log D_r
 \le m_r(m_r-1)\log(8ra_r)\ll r^3.
\]
The first inequality uses $D_r=|\Delta_{K_r}|[\mathcal O_{K_r}:\Z[\beta_r]]^2$. The cubic bound suffices throughout.

For $p\nmid a_rD_r$ in the given interval, the reductions of $A_r$ and $U_r$ have the same number of roots, all simple. By the factorization theorem of Dedekind this is the number of prime ideals of $K_r$ of norm $p$. Since $p>r+1$ for large $P$, $B_r$ is $p$-integral. Division by $A_r$ with unit leading coefficient shows that $Q_r$ is $p$-integral with unit leading coefficient. It contributes at most $r-m_r$ roots with multiplicity, even if the two factors share roots after reduction. The primes dividing $a_rD_r$ contribute at most $O(r^4)$ roots in total by the trivial bound $r$ per prime.

Every prime ideal of norm $p$ with $3P<p<4P$ contributes at least $\log P$ to the sum in Lemma~\ref{primeideal}. Summing the preceding bounds and using the prime number theorem for the contribution of $Q_r$, we obtain
\[
 \sum_{3P<p<4P} b_p(r)
 \ll (1+r-m_r)\frac{P}{\log P}
       +\frac{P^{1-\delta}r^3}{\log P}+r^4 .
\]
Since $r<2P^\eps$, both error terms are $o(P/\log P)$ uniformly in $r$ for each fixed $\eps$ in the stated range. Indeed,
\[
 1-\delta+3\eps<1,\qquad 4\eps<1 .
\]
This proves the assertion.
\end{proof}

\subsection{Conclusion}
\begin{proof}[Proof of Proposition~\ref{transfer}]
Fix $0<\eps<\min\{\delta/3,1/4\}$ and take $R=P^\eps$. Apply Theorem~\ref{big} with $A=2$ at the smaller indices $r/2$. Apart from $O(R/\log^2R)$ even values of $r$ in $[R,2R)$, we have
\[
 r-m_r\ll\sqrt R\,\log^5R .
\]
The excluded values account for $O(PR/(\log P\log^2 R))$ pairs. For each remaining $r$, Lemma~\ref{fieldbound} bounds the number of primes with $b_p(r)>R^{3/4}$ by
\[
 \ll \frac{P}{\log P}\,\frac{\log^5 R}{R^{1/4}}.
\]
Summing over $r$ proves \eqref{condition}. Proposition~\ref{criterion} now gives the claimed density.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{density}]
Cureton and Thorner \cite[Theorem~1.1, version~2]{CT} prove that for every number field $K$, $\zeta_K(s)$ has no zeros in $\operatorname{Re}s>31/32$. Applying this result to each $K_r$ verifies the hypothesis of Proposition~\ref{transfer} with $\delta=1/32$. The proof of that proposition works for every fixed $0<\eps<1/96$, as required by Proposition~\ref{criterion}.
\end{proof}

\paragraph{Use of artificial intelligence.}
OpenAI's ChatGPT contributed to developing the arguments, drafting and revising the manuscript, checking proof steps and references, and running numerical tests. The proofs do not depend on the numerical tests.

\end{document}